\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.02in,top=1.02in,bottom=1in,headheight=15pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{deep}{HTML}{164F59}
\definecolor{rust}{HTML}{9C421F}
\definecolor{muted}{HTML}{475965}
\hypersetup{linkcolor=deep,citecolor=deep,urlcolor=deep,
 pdftitle={No finite setting cutoff for quantum realizability in binary 2 x n Bell scenarios},
 pdfauthor={Ryan Werner Bastek},pdfsubject={Quantum information and Bell correlations}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Qc}{\mathcal Q_{\mathrm c}}
\newcommand{\Qf}{\mathcal Q_{\mathrm{fin}}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\prj}[1]{\ket{#1}\!\langle #1\rvert}
\newcommand{\score}{\mathcal S}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hexg}[1]{\mbox{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}}
\begin{document}
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries No finite setting cutoff for quantum realizability\\[3pt]
in binary \(\boldsymbol{2\times n}\) Bell scenarios\par}
\vspace{11pt}
{\large Ryan Werner Bastek\par}
\vspace{3pt}
{\small\href{https://orcid.org/0009-0006-1988-7715}{ORCID\enspace 0009-0006-1988-7715}\par}
\vspace{3pt}
{\small 1 January 2027\par}
\end{center}
\begin{abstract}
Can one decide whether a probability table has a quantum realization by
checking all restrictions of bounded size? For binary nonsignalling tables with two
Alice settings, checking pairs of Bob settings suffices for locality and
for quantum correlators. For full quantum probabilities there is no such cutoff.
For every \(n\ge3\) we construct a strictly positive rational nonsignalling
binary \(2\times n\) table. Every proper restriction on Bob's side has a
finite-dimensional quantum realization, yet the full table violates an
explicit commuting-operator bound. One setting tests a correlation.
The others constrain partial sums over a mixture of qubit pairs. Removing
any one of these constraints lets us vary two adjacent angles. Alice's outcomes can be unbiased and Bob's
arbitrarily close to unbiased. For fixed \(n\) the distance to the quantum
set can be of linear order in the largest marginal bias. In a second
family, one specified restriction requires exactly \(n-1\) two-qubit
components and has minimum local dimension \(2(n-1)\) on each side
when all shared registers count.
\end{abstract}

\section{The extension question}\label{sec:intro}
Suppose two laboratories can explain each of several overlapping probability
tables using a shared quantum state and local measurements. Must there be one
such explanation for their union? We keep Alice's two measurements on every
table and vary the subset of Bob's measurements. Only observed probabilities
must agree on overlaps. If the state and Alice's operators were already fixed on
the same tensor product, one could simply choose each of Bob's measurements
from a table containing it.

A \emph{behaviour} \(P\) assigns a joint distribution to each pair of settings.
It is nonsignalling if either party's marginal is independent of the other
party's choice. Write \(\Qf\) for behaviours obtained from a fixed bipartite
state and local binary measurements on finite-dimensional tensor factors.
Write \(\Qc\) for the more permissive model allowing a state on one Hilbert
space of arbitrary dimension and measurements commuting across parties.
In both cases the state is independent of the settings. Write \(P|_J\) for
restriction to a set \(J\) of Bob's settings.

\begin{thm}\label{thm:main}
For every \(n\ge2\) there is a strictly positive rational nonsignalling
binary \(2\times n\) behaviour \(P\) with
\[
 P|_J\in\Qf\quad\text{for every nonempty proper }J\subsetneq\{1,\ldots,n\},
 \qquad P\notin\Qc .
\]
Each such restriction admits local dimensions at most \(2n\). Given any
\(\varepsilon>0\), one can also require all Alice marginals to be uniform and
every Bob outcome probability to lie within \(\varepsilon\) of \(1/2\).
\end{thm}

\noindent
For any proposed cutoff \(\ell\ge2\), take \(n=\ell+1\). Every test on at most
\(\ell\) Bob settings passes, yet the full table fails. Two is the smallest
possible number of Alice settings. With just one, sample Alice's output
first and all Bob outputs conditionally on it.

\paragraph{The elementary case \(n=2\).}
The first case in which all two-setting tests can pass and the full table
can fail is \(n=3\). For \(n=2\) take a Popescu--Rohrlich box~\cite{pr}
mixed with 25\% uniform noise. For \(x,y\in\{0,1\}\) and signs
\(\alpha,\gamma\), set
\[
 P(\alpha,\gamma\mid x,y)=\tfrac14\bigl(1+\tfrac34\alpha\gamma(-1)^{xy}\bigr).
\]
Both marginals are uniform and the least entry is \(1/16\). For fixed \(y\),
share a fair sign \(\gamma\). Bob outputs it and Alice outputs
\((-1)^{xy}\gamma\) times an independent sign of mean \(3/4\).
That model needs only a shared bit. The full CHSH score is \(3\), above
the quantum bound \(2\sqrt2\)~\cite{tsirelson}. Indeed, Cauchy--Schwarz
bounds the score by the product of the norms of \((A_0\psi,A_1\psi)\)
and \(((B_0+B_1)\psi,(B_0-B_1)\psi)\), at most \(\sqrt2\) and \(2\)
respectively for signed contractions and a unit vector \(\psi\).

\section{A six-row example}\label{sec:small}
Write Alice's outputs as signs \(A_0,A_1\). Bob uses one signed measurement
\(B\) and \(m=n-1\) further measurements with yes indicators \(E_i\), called flags.
For scoring, set
\[
 X=(A_0-A_1)/2,\qquad Z=(A_0+A_1)/2.
\]
For example, \(\av{XB}=(\av{A_0B}-\av{A_1B})/2\). These expressions use
separate rows of data and require no joint measurement on Alice's side.

\begin{center}
\begin{minipage}{\linewidth}
\centering\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
Alice & Bob & \(++\) & \(+-\) & \(-+\) & \(--\)\\
\midrule
\(A_0\)&\(B\)&1435&57&21&1399\\
\(A_1\)&\(B\)&57&1435&1399&21\\
\addlinespace[3pt]
\(A_0\)&\(E_1\)&704&788&320&1100\\
\(A_1\)&\(E_1\)&704&788&320&1100\\
\(A_0\)&\(E_2\)&384&1108&128&1292\\
\(A_1\)&\(E_2\)&384&1108&128&1292\\
\bottomrule
\end{tabular}\par
\smallskip
\textit{Table 1.} Divide by \(2912\). Alice's sign comes first. For \(E_i\), \(+\) means yes.
\end{minipage}
\end{center}

\noindent
Every pair of Bob's settings admits a quantum realization.
All three together give
\begin{equation}\label{eq:small}
 \av{XB}+\tfrac12\av{(Z-\tfrac18 I)E_1}+\tfrac12\av{(Z-\tfrac38 I)E_2}
 =\frac{689+32+8}{728}=\frac{729}{728}.
\end{equation}
Lemma~\ref{lem:bound} bounds this expression by \(1\) in \(\Qc\).
Subtracting \(1\) from each diagonal numerator in the first row and adding
\(1\) to each off-diagonal numerator, with the opposite changes in row two,
gives a quantum table attaining \(1\). Section~\ref{sec:delete} verifies the
deletions for the displayed table.

\paragraph{Uniform noise.}
Mix the displayed table with a fraction \(\eta\) of the uniform table.
The latter scores \(-1/8\), so the excess over \(1\) becomes
\((1-820\eta)/728\). For \(0<\eta<1/820\) the violation persists, and
each two-setting restriction is still quantum by convexity. In fact it lies
in the relative interior of the quantum set. The uniform table averages
all deterministic sign assignments with positive weights, and these affinely
span the nonsignalling space because the constant, single signs and cross-party
products are linearly independent functions on the sign cube.

\section{Why the local argument stops working}\label{sec:compare}

\paragraph{One free probability.}
In a local model Alice has a joint law for the two answers she would give.
Their marginals fix all four entries once we specify
\(p=\Pr(A_0=+,A_1=+)\). For each Bob setting the feasible \(p\)'s form
a closed interval, the projection of a polytope of joint laws for three
answers. If each Bob pair is local, these intervals intersect pairwise and
hence have a common point. Given the resulting Alice pair, sample Bob's
answers conditionally and independently from the corresponding three-answer
laws. This gives a single local model. See Pironio~\cite[Thm.~1]{pironio}
and Zambrini Cruzeiro and Gisin~\cite[Thm.~1(3)]{zg}.

Petkov~\cite{petkov} and Meyer~\cite{meyer} study how many settings can be
essential to witness nonlocality of a quantum table. Here we ask whether
the table itself admits a quantum realization. For \(n\ge3\), at least one Bob pair in
Theorem~\ref{thm:main} must be nonlocal, since otherwise the local argument
would apply to the full table. That pair is nevertheless quantum.

\paragraph{Two families with growing setting counts.}
Pompili and Weilenmann~\cite[Suppl., pp.~30, 37--38]{pw} exhibit
\(M\times M\) binary behaviours outside the commuting set with every proper
Bob restriction local. Proposition~E5 gives the table in (S167). The
paragraph after (S169) places it in \(\mathrm{GW}_{M-2}\) for \(M\ge2\),
so Proposition~E1 applies to any \(M-1\) Bob settings. Proposition~E6
excludes the full table from \(\Qc\) by the orthogonality argument in
(S170)--(S173).

One can see the locality directly in their \(0,1\) convention. With one
Bob setting omitted, choose uniformly among the \(M-1\) retained labels
and one extra symbol. Bob outputs zero exactly on a match with the chosen
label. For input \(x\), Alice outputs one exactly when the draw is
\(M+2-x\), using the extra symbol if that label is absent. Each event has probability \(1/M\), and their intersection has probability \(1/M\) if
\(x+y=M+2\) and zero otherwise, reproducing (S167) on the retained inputs.

Chaturvedi and Paw{\l}owski~\cite[Sec.~S5.4, pp.~33--34, Eq.~(S56)]{cp}
fix a positive integer \(K\) and a finite level of the Navascu\'es--Pironio--Ac\'in
hierarchy. For sufficiently large \(M\) their positive binary \(M\times M\)
tables pass that level and violate information causality, yet every
restriction to at most \(K\) settings per side is local. In both comparisons
(\(M\ge3,\ K\ge2\)), retaining only two Alice settings makes every Bob
pair local, so the interval argument makes the entire remaining table local.

\paragraph{From one angle to a mixture.}
If we keep only the products of the two signs in expectation, a single
overlap parameter again suffices
\cite[Thm.~1, Eq.~(11)]{tvc}. For full behaviours, Ramanathan's
characterization~\cite[App.~D.1, Thm.~3, Eq.~(D3)]{ram} takes a convex hull
over common-overlap models. In a qubit block the overlap is the cosine of the
angle between Alice's two measurement directions. Different blocks can
carry different angles and conditional states. Thus a common model must
reconcile mixtures across settings. In our construction each flag fixes a
partial sum over those blocks. Deleting one flag frees two adjacent angles
to move. Section~\ref{sec:angles} shows that the number of angles needed
can itself grow with the number of settings.

\section{A family of quantum bounds}\label{sec:bound}
Choose a spacing \(d>0\) with \(md\le3/5\), put \(t_j=jd\) for \(0\le j\le m\),
and take \(-1/3\le k\le0\). For \(0\le s\le1\) define
\begin{equation}\label{eq:fr}
 F(s)=\frac{(1-k^2)s^2}{1+ks},\qquad r(s)=\frac{1-s^2}{(1+ks)^2}.
\end{equation}
Since \(F''(s)=2(1-k^2)/(1+ks)^3\ge16/9\), successive tangents at
\(t_{i-1},t_i\) meet at a unique \(c_i\in(t_{i-1},t_i)\). Their slopes
differ by \(b_i=F'(t_i)-F'(t_{i-1})>0\). Starting with the horizontal
tangent at zero, these crossings occur in order. Hence the maximum of the
tangent lines is
\begin{equation}\label{eq:hinge}
 H(s)=\sum_{i=1}^m b_i(s-c_i)_+,\qquad z_+=\max\{z,0\}.
\end{equation}
In particular \(H(s)=0\) for \(s\le0\), \(H\le F\) on \([0,1]\), and
\(H(t_j)=F(t_j)\) at every grid point.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=11.9cm,y=8.9cm,font=\small]
\fill[deep!7] (0,0) -- plot[domain=0:.54,samples=70] (\x,{\x*\x}) -- (.54,.29) -- (.375,.125) -- (.125,0) -- cycle;
\draw[->,muted] (-.012,0)--(.588,0) node[right] {\(s\)};
\draw[->,muted] (0,-.004)--(0,.33);
\draw[muted!65,densely dashed] (.125,0)--(.125,.052);
\draw[muted!65,densely dashed] (.375,0)--(.375,.15);
\draw[muted!50,dotted] (.25,0)--(.25,.0625) (.5,0)--(.5,.25);
\draw[deep,very thick] plot[domain=0:.548,samples=65] (\x,{\x*\x});
\draw[rust,thick] (0,0)--(.125,0)--(.375,.125)--(.548,.298);
\foreach \x/\y/\j in {0/0/0,.25/.0625/1,.5/.25/2}{
 \fill[deep] (\x,\y) circle (1.75pt);
 \node[below=2pt] at (\x,0) {\(t_{\j}\)};}
\foreach \x/\y/\j in {.125/0/1,.375/.125/2}{
 \fill[rust] (\x,\y) circle (1.5pt);
 \node[below=2pt,rust] at (\x,0) {\(c_{\j}\)};}
\draw[deep,thin] (.316,.102)--(.24,.196)--(.194,.196) node[left] {\(F(s)=s^2\)};
\draw[rust,thin] (.38,.13)--(.462,.086)--(.522,.086) node[right] {\(H(s)\)};
\end{tikzpicture}\par
\small\textit{Figure 1.} For Table 1, \(k=0\), \(d=1/4\). Each corner of \(H\) corresponds to one \(E_i\).
\end{minipage}
\end{center}

\begin{lem}\label{lem:bound}
Every commuting-operator behaviour satisfies
\begin{equation}\label{eq:bound}
 \score=\av{XB}+k\av{Z}+\sum_{i=1}^m b_i\av{(Z-c_i I)E_i}\ \le\ 1 .
\end{equation}
\end{lem}
\begin{proof}
Use a unit vector \(\psi\), passing to a vector representation if necessary.
Alice's signed contractions can be dilated on the same doubled space to
reflections. For each Alice contraction \(A\) and Bob operator \(D\), set
\[
 A\longmapsto\begin{pmatrix} A&\sqrt{I-A^2}\\ \sqrt{I-A^2}&-A\end{pmatrix},
 \qquad D\longmapsto D\oplus D,\qquad \psi\longmapsto\psi\oplus0 .
\]
This preserves the data and cross-party commutation. Now \(XZ=-ZX\) and
\(X^2+Z^2=I\). Split \(\psi=\psi_++\psi_-+\psi_0\) by the positive,
negative and zero spectral subspaces of \(Z\). The operator \(X\) maps each sign sector into the other and preserves the kernel. Bob preserves each sector.

Set \(W=I+k|Z|>0\). It commutes with \(X\) and Bob. Since \(B\) is a
self-adjoint contraction, weighted Cauchy--Schwarz gives
\begin{align*}
 \av{XB}&\le 2\operatorname{Re}\langle X\psi_+,B\psi_-\rangle+\|\psi_0\|^2\\
 &\le\langle\psi_+,(I-Z^2)W^{-1}\psi_+\rangle
       +\langle\psi_-,W\psi_-\rangle+\|\psi_0\|^2.
\end{align*}
Each effect \(0\le E_i\le I\) commutes with \(Z\), so
\((Z-c_iI)E_i\le(Z-c_iI)_+\). On the positive spectrum use
\((1-s^2)/(1+ks)+ks+F(s)=1\). On the negative spectrum
\(W+kZ=I\) and \(H(Z)=0\). The kernel contributes at most \(\|\psi_0\|^2\),
which completes the bound.
\end{proof}

\section{A saturating model and a change to one column}\label{sec:boundary}
The following parameters specify the tables we use, with \(x=0,1\).
\[
 \av{A_x}=a,\quad \av B=0,\quad \av{A_x B}=(-1)^x\beta,\quad
 \av{E_i}=q_i,\quad \av{A_x E_i}=w_i .
\]
In particular, for signs \(\alpha,\gamma\) the probabilities are
\begin{align}
 P(\alpha,\gamma\mid x,B)&=\tfrac14(1+\alpha a+\alpha\gamma(-1)^x\beta),
 \label{eq:prob}\\
 P(\alpha,+\mid x,E_i)&=\tfrac12(q_i+\alpha w_i),&
 P(\alpha,-\mid x,E_i)&=\tfrac12(1+\alpha a-q_i-\alpha w_i).\notag
\end{align}
They are normalized and nonsignalling whenever nonnegative.

\paragraph{Two-dimensional blocks.}
Give each party a direct sum of \(m+1\) qubit spaces, indexed by \(j=0,\ldots,m\).
For the moment take arbitrary positive weights \(u_j,v_j\) and
\(s_j\in[0,3/5]\). Put \(N=\sum_j(u_j+v_j)\). Use the unit vector
\[
  \psi=\frac{1}{\sqrt N}\sum_{j=0}^m
   \bigl(\sqrt{u_j}\ket{j,0}_A\ket{j,0}_B+
         \sqrt{v_j}\ket{j,1}_A\ket{j,1}_B\bigr).
\]
With the standard Pauli matrices, take block diagonal measurements given on
block \(j\) by
\[
 A_x=s_j\sigma_z+(-1)^x\sqrt{1-s_j^2}\,\sigma_x,\qquad
 B=\sigma_x,\qquad E_i=\mathbf 1_{\{j\ge i\}}\prj{0}.
\]
The matrix \(\sigma_x\) is the same Pauli matrix for both settings. In this
block the overlap of Alice's directions is \(2s_j^2-1\), and its mixing
weight is \((u_j+v_j)/N\). Evaluating the correlations gives
\begin{equation}\label{eq:mom}
\begin{aligned}
 Na&=\sum_j s_j(u_j-v_j),& N\beta&=2\sum_j\sqrt{u_jv_j(1-s_j^2)},\\
 Nq_i&=\sum_{j\ge i}u_j,& Nw_i&=\sum_{j\ge i}u_js_j .
\end{aligned}
\end{equation}
On the grid take \(s_j=t_j\) and \(v_j=u_jr(t_j)\). The following square identity
explains saturation of \eqref{eq:bound} block by block.
\begin{equation}\label{eq:square}
 u+v-ks(u-v)-uF(s)-2\sqrt{uv(1-s^2)}
   =(1+ks)\bigl(\sqrt v-\sqrt{u r(s)}\bigr)^2 .
\end{equation}
At \(t_j\), exactly the flags \(i\le j\) are active. Thus the sum of the flag terms in \(N\score\) from this block is
\(u_jH(t_j)=u_jF(t_j)\). The right side of \eqref{eq:square} vanishes, so
\(\score=1\). For rational \(d,k,u_j\), all probabilities are rational since
the radical in \(N\beta/2\) reduces to \(u_j(1-t_j^2)/(1+kt_j)\).

\paragraph{The target table.}
Keep \(a,q_i,w_i\) fixed and replace the boundary value of \(\beta\) by
\begin{equation}\label{eq:target}
 \beta_*=\beta+\Delta/N,\qquad \Delta>0 .
\end{equation}
Its score is \(1+\Delta/N\). Deleting \(B\) leaves the boundary realization.
It remains to choose a rational \(\Delta\) for which all the other deletions
work. This will also prove positivity of the changed rows.

\section{What deleting a setting permits}\label{sec:delete}
Assume \(u_j\ge1\). Only the flag \(E_i\) distinguishes the adjacent
blocks \(i-1\) and \(i\) in \eqref{eq:mom}. When it is removed, move the
two parameters toward each other and transfer weight between the two
lower components. For \(0<g<d/2\) take
\begin{equation}\label{eq:move}
\begin{aligned}
 s'_{i-1}&=t_{i-1}+g/u_{i-1},&s'_i&=t_i-g/u_i,\\
 v'_{i-1}&=v_{i-1}+\xi,&v'_i&=v_i-\xi,&
 \xi&=\frac{g\bigl(r(t_{i-1})-r(t_i)\bigr)}{s'_i-s'_{i-1}}.
\end{aligned}
\end{equation}
All other parameters stay fixed. Each retained sum contains both blocks
or neither, preserving \(N,q_j,w_j\) for \(j\ne i\). The change in \(Na\) is
\(-g(r(t_{i-1})-r(t_i))+\xi(s'_i-s'_{i-1})=0\).

Take \(g\) small enough that both new weights are positive. We verify
this below for each step size used. Let \(\beta'\) denote the resulting
correlation in \eqref{eq:mom}.
Subtract \eqref{eq:square} before and after, using the invariance of \(Na\).
This gives
\begin{equation}\label{eq:gain}
\begin{aligned}
 N(\beta'-\beta)&=G-C,\\
 G&=\sum_{j=i-1}^{i}u_j\bigl(F(t_j)-F(s'_j)\bigr),\\
 C&=\sum_{j=i-1}^{i}(1+ks'_j)
           \bigl(\sqrt{v'_j}-\sqrt{u_jr(s'_j)}\bigr)^2 .
\end{aligned}
\end{equation}
The gain is linear to first order and the cost at most quadratic. With \(g=d/64\),
\[
 G=\int_0^g\!\bigl[F'(t_i-z/u_i)-F'(t_{i-1}+z/u_{i-1})\bigr]\,dz
 \ \ge\ \tfrac{16}{9}(d-2g)g .
\]
On \([0,3/5]\), \(r\ge16/25\) and
\(\lvert r'(s)\rvert=2|s+k|/(1+ks)^3\le3\). Hence
\(\lvert\xi\rvert\le3gd/(d-2g)\le4g\). For each moved block we have
\[
 v'_j\ge16u_j/25-4g\ge u_j/2,\qquad
 |v'_j-u_jr(s'_j)|\le4g+3g=7g .
\]
Since \(u_jr(s'_j)\ge u_j/2\) as well, rationalizing the square-root
differences gives \(C\le49g^2\). Hence
\[
 N(\beta'-\beta)\ \ge\ \tfrac{16}{9}(d-2g)g-49g^2
   \ >\ d^2/128=:\Delta .
\]
Replace \(B\) in this model by \((\beta_*/\beta')B\). This preserves its
zero mean and gives exactly the required rows. Both effects of this scaled
measurement are positive definite and both Alice signs occur. Thus every
\(B\) row is strictly positive. For each flag in the boundary
model, an active block gives positive probability to each Alice sign
with either Bob outcome since \(t_j<1\) and both weights are positive. This proves the first assertion of
Theorem~\ref{thm:main} for rational parameters, by further restriction.

\paragraph{Larger step for Table 1.}
Take \(k=0\), \(u_j=1\), \(d=1/(2m)\), \(g=d/8\). Now
\(\xi=(v_{i-1}-v_i)/6\), \(|\xi|\le4g/3\), and \(|r'|\le1\) on \([0,1/2]\).
In each term of \(C\) the radicands are at least \(1/2\) and differ by at most \(7g/3\).
Thus \(G=2g(d-g)=14g^2\) and \(C\le49g^2/9\), allowing
\(\Delta=d^2/8=8g^2\). With \(m=2\), \(N=91/16\) and
\(\beta=86/91\), this gives \(\beta_*=689/728\) and Table 1.

\section{How much marginal bias is needed?}\label{sec:bias}
Let \(e(P)\) be the largest absolute difference of a one-party outcome probability
from \(1/2\). Write \(D(P,Q)\) for the maximum over setting pairs of the total
variation distance between the two joint distributions, and
\(D(P,\mathcal C)=\inf_{Q\in\mathcal C}D(P,Q)\).

\begin{prop}\label{prop:order}
For fixed \(n\ge3\) there are examples in Theorem~\ref{thm:main} with uniform
Alice marginals and arbitrarily small positive \(e=e(P)\) such that
\begin{equation}\label{eq:dist}
 \frac{e}{4000(n-1)^3}\ \le\ D(P,\Qc)\ \le\ D(P,\Qf)\ \le\ e .
\end{equation}
The upper bound \(D(P,\Qf)\le e(P)\) holds for any nonsignalling binary
\(2\times n\) table whose restriction to each Bob pair is quantum.
\end{prop}

\begin{proof}
Take \(d=3/(5m)\), \(u_j=1\) for \(0\le j<m\) and \(\Delta=d^2/128\).
At \(k=-1/3\) we have
\[
 r(s)-1=\frac{10s(3/5-s)}{9(1-s/3)^2}.
\]
For \(m\ge2\), take rational \(k\) approaching \(-1/3\) from above.
For all sufficiently close \(k\), \(1<r(t_j)<2\) at the interior points,
and \(r(t_m)<1\). Choose the rational weight
\[
 u_m=\frac{\sum_{j=1}^{m-1} t_j(r(t_j)-1)}
              {t_m(1-r(t_m))}.
\]
It tends to infinity, so we may take \(u_m\ge1\). Equation~\eqref{eq:mom}
now gives \(a=0\). For the remaining case \(m=1\) of Theorem~\ref{thm:main},
use \(k=-1/3\) and let \(u_m\) grow through positive integers. Again \(a=0\).

The \(q_i\) decrease with \(i\). In both cases,
\[
 N(1/2-q_1)=1+\tfrac12\sum_{j=1}^{m-1}
       (r(t_j)-1)(1-t_j/t_m)>0,\qquad
 Ne=N(1/2-q_m)\le 3m/2 ,
\]
where \(N(q_1-q_m)=m-1\). Hence \(e\to0\), completing
Theorem~\ref{thm:main}. Each unweighted expectation in
\eqref{eq:bound} changes by at most \(2D\), since its row scores have range
at most two. Also \(\sum_i b_i=F'(3/5)\le15/8\), directly from
\eqref{eq:fr}. Thus \(\lvert\score(P)-\score(Q)\rvert\le
2(1+|k|+15/8)D(P,Q)\le7D(P,Q)\). The violation gives
\(D(P,\Qc)\ge\Delta/(7N)\ge e/(4000m^3)\).

For the upper bound encode all outcomes by signs. Simultaneously flip both
signs with probability \(1/2\). The resulting table \(\bar P\) has zero
means and unchanged correlators. In a row with means \(a_x,b_y\) the
total variation change is \(\max(|a_x|,|b_y|)/2\), so \(D(P,\bar P)=e\).
By the correlator criterion~\cite[Thm.~1]{tvc}, \(\bar P\in\Qf\).

For clarity, here is the criterion directly. A quantum pair gives real unit
vectors for its correlators by applying dilated signed observables to the
state and taking real inner products. For one column with correlators \(p,q\),
the possible inner products of Alice's two unit vectors form the interval
\[
 \left[pq-\sqrt{(1-p^2)(1-q^2)},\ pq+\sqrt{(1-p^2)(1-q^2)}\right]
\]
by positivity of the three-vector Gram matrix. The intervals intersect
pairwise, hence all contain a common point. Fix Alice vectors in
\(\mathbb R^3\) with this inner product and realize each Bob vector separately.
On a maximally entangled qubit pair, Pauli observables along these vectors,
transposed on Bob's side, realize precisely \(\bar P\).
\end{proof}

\section{Dimension and the number of qubit components}\label{sec:angles}

A construction with many qubit blocks leaves open whether a smaller model
can reproduce the same data. We answer this for one deletion. We count
the dimension of each party's full space, including any shared classical
register used to select measurements~\cite{dw,svw}. Private randomization
is allowed. The weights here differ from those in Proposition~\ref{prop:order}.

\begin{prop}\label{prop:dim}
For every \(m=n-1\ge2\) there is a table as in the first assertion of
Theorem~\ref{thm:main} for which deleting \(E_m\) leaves a \(2\times m\)
table \(T_m\) of minimum local dimension \(2m\) on each side. In finite
tensor models with projective Alice measurements, the minimum number of
distinct eigenvalues of \((A_0A_1+A_1A_0)/2\) with positive probability
in the state is \(m\).
\end{prop}

\begin{proof}
Take \(m=n-1\), \(k=0\), \(d=1/(2m)\), \(u_0=64m\), \(u_j=4\) for
\(1\le j<m\), \(u_m=1\) and \(\Delta=d^2/128\). Then
\(c_i=(i-1/2)d\) and \(b_i=2d\). Delete \(E_m\), writing \(\score_-\)
for the remaining score. The removed term is \(2d(t_m-c_m)/N=d^2/N\).
For bookkeeping put \(\widetilde E_i=E_i\) for \(i<m\),
\(\widetilde E_m=0\) and \(\widetilde q_i=\av{\widetilde E_i}\).
The retained data obey
\begin{equation}\label{eq:budget}
 1-\score_-=\frac{d^2-\Delta}{N},\qquad
 \widetilde q_j-\widetilde q_{j+1}\ge \frac4N
 \quad(1\le j<m).
\end{equation}
The last difference is \(5/N\). All previous ones are \(4/N\).

\emph{Forcing distinct angles.}
First take \(A_0,A_1\) to be reflections. Let \(P_*=\mathbf1_{(0,c_1]}(Z)\)
and \(P_j=\mathbf1_{(c_j,c_{j+1})}(Z)\) for \(1\le j<m\).
The proof of Lemma~\ref{lem:bound} at \(k=0\) gives
\(\av{XB}\le1-\av{Z_+^2}\). Consequently
\[
 R=Z_+^2-2d\sum_{i=1}^{m-1}(Z-c_iI)E_i
 \quad\text{satisfies}\quad \av R\le 1-\score_- .
\]
We claim \(R\ge0\) and
\begin{equation}\label{eq:band}
 \widetilde E_j-\widetilde E_{j+1}\le P_j+4R/d^2\quad(1\le j<m),
 \qquad \mathbf1_{(c_1,\infty)}(Z)\le E_1+4R/d^2 .
\end{equation}
On a \(Z\)-eigenspace of eigenvalue \(s\), evaluate in any unit vector.
The inequalities are affine in the expectations of the \(m-1\) effects,
so it suffices to check the vertices of the unit cube. This relaxation
requires no commutation among Bob's effects. Let the ones occur at
\(i_1<\cdots<i_r\). For \(s\ge0\) the value of \(R\) is
\[
 s^2-2d\sum_{\ell=1}^r(s-c_{i_\ell})
   =(s-rd)^2+2d^2\sum_{\ell=1}^r(i_\ell-\ell).
\]
For \(s<0\) it is zero for the empty set and at least \(d^2\) otherwise.
In the first inequality a positive left side means a one followed by a
zero at \(j,j+1\). Either some index was skipped, costing at least \(2d^2\)
for \(s\ge0\), or the ones are exactly \(1,\ldots,j\). In the latter case
\((s-jd)^2\ge d^2/4\) outside the band. For the second inequality suppose \(s>c_1\)
and the first entry is zero. A nonempty set must skip index one, while
the empty set costs \(s^2>d^2/4\). This proves both claims.

By \eqref{eq:budget} and \eqref{eq:band}, for \(1\le j<m\),
\[
 \av{P_j}\ge\frac4N-\frac{4(d^2-\Delta)}{Nd^2}=\frac{1}{32N}>0 .
\]
Each band supplies a distinct value of \(2Z^2-I=(A_0A_1+A_1A_0)/2\).
Each positive eigenvalue \(s<1\) there has a partner \(-s\) since
\(XZ=-ZX\) and \(X^2=I-Z^2\). If \(\av{P_*}>0\), we already have \(m\)
distinct values and at least \(2m\) dimensions.

\emph{The remaining angle.}
If \(\av{P_*}=0\), the positive spectral mass \(p\) of \(Z\) satisfies
\[
 p\le q_1+4(1-\score_-)/d^2\le(4m+1)/N\le 9/256 ,
\]
since \(N\ge128m\) and \(m\ge2\). The two nonzero sign sectors then
contribute at most \(2\sqrt p\le3/8\) to \(\av{XB}\), as in
Lemma~\ref{lem:bound}. The flag terms contribute at most
\(2d(m-1)q_1\le1/32\). Since \(\score_->29/32\), the kernel of \(Z\)
must contribute more than \(1/2\) to \(\av{XB}\). In particular it has
positive mass. If it were one-dimensional on Alice's side, \(X\) would
be a fixed sign there. Writing \(p_0\) for its mass, the absolute kernel
contribution would be at most \(\min(p_0,1-p_0)\) because \(\av B=0\).
Thus the kernel adds at least two dimensions and the overlap value \(-1\).

For general binary measurements, independently round each eigenvalue of
each Alice contraction to a random sign of that mean. This gives reflections
on the original space. The mean score is unchanged by linearity. Some
pair therefore achieves at least the original \(\score_-\), preserving Bob's
marginals. The proof needs only these marginals
and \(1-\score_-\le(d^2-\Delta)/N\), so the same lower bound applies. If Bob's dimension is \(b\), purify the
original state on Alice's side and compress her measurements to the
Schmidt support, of dimension at most \(b\)~\cite[p.~2, before Eq.~(2)]{svw}.
The resulting contractions reproduce the table, so \(b\ge2m\) as well.

\emph{Attaining the bound.}
In the boundary model merge the last two blocks into one. Write
\(s=(4t_{m-1}+t_m)/5\) and replace their weights by
\[
 U=5,\qquad V=v_{m-1}+v_m-h,\qquad
 h=\frac{4d^2(t_{m-1}+t_m)}{5s}.
\]
Add \(h\) to \(v_0\). This preserves \(N\) and all retained \(q_i,w_i\).
Merging alone decreases \(Na\) by \(4d^2(t_{m-1}+t_m)/5\), exactly
restored by \(sh\). Indeed the loss is
\(4t_{m-1}^3+t_m^3-s(4t_{m-1}^2+t_m^2)\). In \eqref{eq:square} the gain from averaging is
\(4t_{m-1}^2+t_m^2-5s^2=4d^2/5\). Since \(h\le2d^2\), \(V\ge3\)
and \(5r(s)-V=4d^2/5+h\), the two square costs total at most
\[
 \frac{(14d^2/5)^2}{12}+\frac{h^2}{4u_0}<2d^4 .
\]
Thus \(N\beta\) increases by more than \(\Delta\). Scaling \(B\) as in
Section~\ref{sec:delete} gives the target with exactly \(m\) qubit blocks
and \(m\) different overlaps.
\end{proof}

\paragraph{Counting components.}
Write \(\mathcal Q_D\) for binary \(2\times m\) tables with local dimensions
at most \(D\) and no external shared randomness. A two-qubit component
is any member of \(\mathcal Q_2\), allowing mixed states and general binary
measurements. Let \(D_m\) be the least \(D\) with \(\mathcal Q_D=\Qf\),
and \(K_m\) the fewest components sufficient to express every table in
\(\Qf\) as a convex mixture. The latter is the quantum Carath\'eodory number
of Donohue and Wolfe~\cite[Eq.~(6)]{dw} adapted to this scenario.

\begin{cor}\label{cor:mixtures}
The minimum number of two-qubit components for \(T_m\) is \(m\).
For every \(m\ge2\),
\[
 m\le K_m\le 3m+2,\qquad 2m\le D_m\le 2K_m\le 6m+4.
\]
Moreover, \(\mathcal Q_D\) is nonconvex for every integer \(2\le D<2m\).
\end{cor}

\begin{proof}
Give each party \(r\) orthogonal qubit blocks. A mixture of \(r\) components
is realized in dimension \(2r\) by placing each weighted state on its matching
block pair and using block diagonal measurements. Proposition~\ref{prop:dim} therefore forces
\(r\ge m\) for \(T_m\). Conversely, deleting the coherences between the
\(m\) matching blocks of the merged state leaves all probabilities unchanged,
giving a mixture of exactly \(m\) components.

For the general upper bound we use the argument of Panahi et
al.~\cite[Sec.~II.D, Eqs.~(7)--(8) and Thm.~7]{panahi}.
Indeed, \(\Qf=\operatorname{conv}(\mathcal Q_2)\). To see the forward
inclusion, decompose the state into pure states and round Alice's signed
measurements as above, keeping the entire mixture. Jordan's lemma splits
her two reflections into common invariant blocks of size at most two.
Conditioning on a block gives a pure state of Schmidt rank at most two,
so Bob can compress to a qubit. The reverse inclusion follows by direct sum.

The set \(\mathcal Q_2\) is a continuous image of a product of convex
sets of states and effects, hence path connected. The \(2+m\) means and
\(2m\) correlators give affine dimension at most \(3m+2\).
Fenchel's refinement of Carath\'eodory's theorem thus gives
\(K_m\le3m+2\), and the direct sum gives \(D_m\le 2K_m\).
Finally \(T_m\) is a mixture of points in \(\mathcal Q_2\subseteq\mathcal Q_D\)
but lies outside \(\mathcal Q_D\) for \(2\le D<2m\).
\end{proof}

Both worst-case costs grow linearly. The exact minima \(m\) and \(2m\)
apply to \(T_m\). With a free shared label, each party needs only a qubit
in each branch.

\paragraph{Nonconvexity at fixed dimension.}
P\'al and V\'ertesi~\cite[arXiv version, p.~2]{pv} proved nonconvexity
at local dimension \(D\) with an even number \(s\ge D^2\) of binary
settings per party. De Vicente~\cite[Cor.~6]{dv} removed the parity
restriction. Donohue and Wolfe~\cite[Prop.~2]{dw} proved nonconvexity
for qubits already at \(2\times2\). In Corollary~\ref{cor:mixtures},
Alice has just two settings and the same \(T_m\) witnesses nonconvexity
for every integer \(2\le D<2m\).

Sharing Alice's pair of answers suffices to realize every local table
in \(\mathcal Q_4\), as in Section~\ref{sec:compare}. For \(m\ge3\) this set
is nevertheless nonconvex. The witness \(T_m\) is nonlocal even for \(m=2\). On \(B,2E_1-I\)
the CHSH score is \(2(\beta_*+2w_1-a)\), which exceeds two since
\eqref{eq:mom} and \eqref{eq:target} give
\[
 N(\beta_*+2w_1-a-1)=\Delta+\sum_{j=1}^m u_jt_j(2-t_j-t_j^2)>0.
\]

\paragraph{Comparison with dimension bounds.}
In the \(4\times 2m\) matrix \(M\) of \(T_m\), rows index Alice's
setting and outcome, columns Bob's. Summing over Alice's outcomes gives
the same row for either setting by nonsignalling. Thus
\(\operatorname{rank} M\le3\), so de Vicente's bound
\(\lceil\sqrt{\operatorname{rank} M}\rceil\)~\cite[Sec.~III.A, Obs.~4]{dv},
whose proof applies to rectangular tables, certifies at most two.

The fidelity bound of Sikora, Varvitsiotis and Wei~\cite[Eqs.~(5)--(11)]{svw}
certifies at most three. In any pure realization each unrounded expression
is at most \(1/\operatorname{Tr}(\rho^2)\) for the reduced state \(\rho\).
Indeed, for either party the squared classical fidelity after any measurement
on two subnormalized conditional states bounds their trace product from
above. Summing the products over both outcome indices gives
\(\operatorname{Tr}(\rho^2)\) since each ensemble sums to \(\rho\). In the merged state, block zero supplies
two Schmidt probabilities at least \(64m/N\). Since \(N<136m\),
\(\operatorname{Tr}(\rho^2)\ge 2(64/136)^2=128/289\), giving the ceiling
\(\lceil289/128\rceil=3\).

\paragraph{Two settings on each side.}
Sun, Wang and Yu~\cite[App.~D.3, Eqs.~(D24)--(D31)]{swy} exhibit the
triangular face \(F_1=\operatorname{conv}\{Q,L_{++},L_{+-}\}\). We deduce
that its relative interior requires dimension four per party.
Each party's two means determine the three weights, since the local
vertices give \((1,1),(1,-1)\) and the first mean of \(Q\) is less than
one. Rounding Alice's measurements preserves the supporting score in
every positive-weight branch and fixes Bob's means. Each branch therefore
gives the same point of \(F_1\). Round Bob likewise.

In the Jordan blocks of these reflections, the endpoint tests and (D29)
of~\cite{swy} for the first supporting functional allow only the overlap
pairs \((1,1),(-1,-1),(-1/2,\cos(19\pi/15))\) at saturation.
The endpoints give the two deterministic vertices by (D26)--(D28).
At the interior pair the slack operator has zero determinant and
positive third elementary symmetric coefficient. Its kernel is a line,
giving only \(Q\). All three weights are positive, so the distinct
overlaps require orthogonal sectors of dimensions at least \(1,1,2\)
on each side. The direct sum attains four.

\section{Scope and reproducibility}
Each restriction may use its own source and measurements. The full
table is a mathematical construction. We make no experimental claim.

\paragraph{Exact checks.}
Run \texttt{python3 anc/check.py} with Python 3.9 or later. The script
reconstructs Table~1 and checks the families for \(2\le n\le256\)
using rational arithmetic. For Section~\ref{sec:bias} it uses \(p=10,25,50,90\)
and \(k=-1/3+d/2^p\) for \(m\ge2\), or \(k=-1/3,\ u_m=2^p\) for \(m=1\).

For an omitted flag let \(\sqrt x+\sqrt y\) be the two new terms in
\(N\beta'/2\), and let \(h\) be the sum of the original terms plus \(\Delta/2\).
For \(x,y,h\ge0\) set \(z=h^2-x-y\). Then
\[
 \sqrt x+\sqrt y>h\quad\Longleftrightarrow\quad z<0\ \text{ or }\ 4xy>z^2 .
\]
The run checked 1,529 tables, 197,368 deletions and 195,839 strict radical
comparisons, plus the noisy Popescu--Rohrlich box. For the 254 tables
\(T_m\) it also checked the merger, CHSH violation and purity estimate.
The proofs establish the claims for arbitrary \(n\).

\begin{samepage}
\paragraph{Contribution and use of AI.}
Ryan Werner Bastek initiated and directed the investigation of when overlapping
observations admit a common model. OpenAI's ChatGPT, identified by the
contributor as ChatGPT 6.3 Astra Pro, formulated the specific Bell problem,
developed the constructions and proofs, searched the literature, wrote and
ran the computational checks, and drafted this article. Bastek provided
comments from Anthropic's Claude that identified reference~\cite{cp} and
suggested clarifications. Further checks with ChatGPT
led to the dimension argument in Section~\ref{sec:angles}. No independent
human expert review or formal proof verification is claimed.\par
\end{samepage}

\begingroup
\fontsize{9.35}{11.0}\selectfont
\phantomsection\pdfbookmark[1]{References}{references}

\endgroup
\end{document}